\documentclass[11pt]{article}
\usepackage[a4paper,hmargin=2.4cm,vmargin=2.2cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{enumitem}
\setlist{itemsep=1pt,parsep=1pt,topsep=3pt}
\usepackage[hyphens]{url}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Pb}{\mathbb{P}}
\newcommand{\LL}{\mathcal{L}}

\newcommand{\Aa}{\mathcal{A}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Rea}{\operatorname{Re}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\dn}{d\nu}
\newcommand{\eps}{\varepsilon}
\newcommand{\smin}{s_{\min}}
\newcommand{\smax}{s_{\max}}
\allowdisplaybreaks[1]
\title{Relaxation of a critically driven collective spin}
\author{Sebastian Senge\\Independent Researcher}
\date{}
\begin{document}
\maketitle
\begin{abstract}
A spin of length $S$ is driven by the Hamiltonian $wS_x$ and decays collectively with the jump operator $S^{-1/2}S^-$. This is the model of cooperative resonance fluorescence, also known as a boundary time crystal. We study the critical window $w=1+\delta S^{-2/3}$ with fixed $\delta$, where, to our knowledge, only non-rigorous results were available. We prove that the trace-norm mixing time is at least of order $S^{1/3}$. For $\delta>-3/8$, which includes the critical drive $w=1$, we prove that it is at most of order $S\log S$ and that every non-zero eigenvalue of the generator has real part at most $-c/S$. For the stationary state we prove convergence in trace norm after rescaling and give the explicit limit law of $S_z/S^{2/3}$. Its density has a tail $1/P^2$, so typical values of $S_z/S$ are of order $S^{-1/3}$ while the root mean square is of order $S^{-1/6}$. At $w=1$, on the time scale $S^{1/3}$ and for initial states bounded by a fixed multiple of the stationary state, limits of the law of $S_z/S^{2/3}$ satisfy the equation of a diffusion with drift $P^2/2$ that leaves at $+\infty$ and returns at $-\infty$. We determine the eigenvalues of this limit equation through a self-adjoint problem on the half-line and show that the slowest one governs the decay of one observable for suitable initial states. The true power of $S$ in the mixing time remains open.
\end{abstract}

\section{Introduction}

Let $S_x,S_y,S_z$ be the spin operators of length $S$, acting on a space of dimension $2S+1$, and let $S^\pm=S_x\pm iS_y$. We consider the master equation
\begin{equation}\label{lind}
\dot\rho=\LL\rho=-i[wS_x,\rho]+\frac1S\Bigl(S^-\rho S^+-\tfrac12\{S^+S^-,\rho\}\Bigr),\qquad w>0 .
\end{equation}
It describes $2S$ two-level atoms that are driven by a laser and emit light only as a group \cite{walls,drummond}. In recent years the same model has been studied as a boundary time crystal \cite{iemini}. The behaviour changes at the critical drive $w=1$: for $w<1$ the spin settles quickly, and for $w>1$ it oscillates for a long time. We ask how long relaxation takes at and near $w=1$, and what the stationary state looks like there.

\subsection*{Known results}
The stationary state has been known exactly since 1979 \cite{puri}. Critical slowing down was described in 1978 \cite{walls}: below the critical drive the relaxation time grows like the distance to the critical drive to the power $-1/2$. The size $|w-1|\sim S^{-2/3}$ of the critical window, the normalisation constant and mean values of the spin in the stationary state were derived in \cite{barberena} by non-rigorous arguments and compared with numerical values. For fixed $w>1$ a public record that has not been refereed \cite{pc} claims a proof that the gap of the generator is of order $1/S$, with a computed constant; it does not treat the critical point. We know of no proved bound on the gap or on the mixing time at the critical drive.

\subsection*{Results}
Throughout, $w=1+\delta S^{-2/3}$, and $C,c>0$ denote constants that do not depend on $S$. We write $\norm{\cdot}_1$ for the trace norm, $\norm{\cdot}_2$ for the Hilbert--Schmidt norm and $\norm\cdot$ for the operator norm. The mixing time to accuracy $\eta$ is the first time after which $\norm{\rho_t-\sigma}_1\le\eta$ for all initial states, where $\sigma$ is the stationary state.
\begin{itemize}
\item \emph{Stationary state} (Theorems \ref{th1} and \ref{th2}). After rescaling, $\sigma$ converges in trace norm, and $S_z/S^{2/3}$ has an explicit limit law. The scaling was known non-rigorously \cite{barberena}; the limit law and the convergence are proved here. The density falls off like $1/P^2$. Hence typical values of $S_z/S$ are of order $S^{-1/3}$, but its root mean square is of order $S^{-1/6}$.
\item \emph{Lower bound for the mixing time} (Theorem \ref{th3}). For a small enough fixed accuracy the mixing time is at least $cS^{1/3}$. The order $S^{1/3}$ follows informally from \cite{barberena,walls}; new is the proof as a lower bound.
\item \emph{Upper bound} (Theorem \ref{th6}). For $\delta>-3/8$ the mixing time is at most $CS\log S$, and every eigenvalue $-\lambda\ne0$ of $\LL$ satisfies $\Rea\lambda\ge c/S$. For the other values of $\delta$ we have the weaker bound $\Rea\lambda\ge cS^{-7/3}$ (Proposition \ref{p60}).
\item \emph{Limit equation at $w=1$} (Proposition \ref{p4} and Theorem \ref{th5}). On the time scale $S^{1/3}$ every limit of the law of $S_z/S^{2/3}$ satisfies a diffusion equation with drift $P^2/2$ and re-entry at $-\infty$, for initial states bounded by a multiple of $\sigma$. The eigenvalues of this equation are explicit in terms of a self-adjoint problem. The smallest real part is $\mu_1/4$ with the computed value $0.535$, and the corresponding eigenvalue governs the decay of one observable. So no bound $M e^{-\gamma S^{-1/3}t}$ with $\gamma>\mu_1/4$ and fixed $M$ can hold for all initial states along a sequence $S\to\infty$.
\end{itemize}
To our knowledge these statements are new, with the reservations made above. We did not compare them with \cite{drummond}, which treats observables and moments of this model and may contain statements on the stationary state at finite $S$. The type of the limit density has been known since \cite{halperin}, and the one-dimensional diffusion is a standard object, the noisy saddle-node bifurcation. The decay rates in \cite{hathcock} belong to the case in which the variable is removed at $+\infty$; here it returns at $-\infty$, which gives other, complex eigenvalues. We found no source for these, but they may be known in one of the fields in which this diffusion is used.

Open are the true power of $S$ in the mixing time, which lies between $S^{1/3}$ and $S\log S$, and any upper bound on the gap. In particular we do not show that the gap is of order $S^{-1/3}$ or that $\mu_1/4$ is a limit of eigenvalues of the spin system.

\subsection*{Notation}
Let $m$ be the eigenvalue of $S_z$. Put
\[J=S^-+iwS .\]
Then $\LL\rho=\frac1S\bigl(J\rho J^\dagger-\frac12\{J^\dagger J,\rho\}\bigr)$, since the cross terms give exactly the Hamiltonian $wS_x$. We denote by $\LL^*$ the generator in the Heisenberg picture and by $\smin,\smax$ the smallest and largest singular values. The matrix $J$ is triangular with diagonal entries $iwS$, hence invertible. With
\[T=J^{-1},\qquad \sigma=\frac{(J^\dagger J)^{-1}}{Z}=\frac{TT^\dagger}Z,\qquad Z=\tr TT^\dagger,\]
we have $J\sigma J^\dagger=1/Z$ and therefore $\LL\sigma=0$. This is the known stationary state \cite{puri}. It is the only one, because $1,J,J^\dagger$ generate the irreducible spin algebra and $\sigma$ is faithful. For operators, $|A|^2=A^\dagger A$.

\section{The stationary state}

Embed $\mathbb C^{2S+1}$ in $L^2(\R)$: the basis vector $m$ is mapped to $S^{1/3}$ times the indicator function of the cell of width $S^{-2/3}$ at $P=mS^{-2/3}$, after the diagonal gauge $\psi(m)=(-i)^m\phi(m)$. Let $\Phi(P)=P^3/6+\delta P$, and let $t$ be the integral operator with kernel
\[t(P,P')=\ind_{\{P'>P\}}\,e^{\Phi(P)-\Phi(P')} .\]

\begin{theorem}\label{th1}
Let $w=1+\delta S^{-2/3}$ with fixed $\delta$. Up to sign and phase, $S^{1/3}T\to t$ in Hilbert--Schmidt norm. Hence
\[S^{2/3}Z\to c(\delta)=\sqrt\pi\int_0^\infty r^{-1/2}\exp\Bigl(-\frac{r^3}{12}-2\delta r\Bigr)dr,\]
$\sigma\to tt^\dagger/c(\delta)$ in trace norm, and $S_z/S^{2/3}$ converges in law to the density
\[\pi(P)=\frac1{c(\delta)}\int_P^\infty e^{2\Phi(P)-2\Phi(P')}dP' .\]
In particular $c(0)=\frac{\sqrt\pi}3\,12^{1/6}\,\Gamma(\tfrac16)=4.97605\ldots$. All bounds are uniform for $\delta$ in compact sets.
\end{theorem}
\begin{proof}
Let $a_l^2=S(S+1)-l(l-1)=N^2-(l-\frac12)^2$ with $N=S+\frac12$. In the gauge above, $J\phi=g$ reads, up to phases, $a_{m+1}\phi(m+1)-wS\phi(m)=g(m)$. Solving downwards from $m=S$ gives
\begin{equation}\label{T}
|T(m,m')|=\frac1{wS}\prod_{l=m+1}^{m'}\frac{a_l}{wS}\quad(m'\ge m),\qquad T(m,m')=0\quad(m'<m),
\end{equation}
and in this gauge all entries have one sign. Put $n=m'-m$ and $X=(m+m')/2$. The sum of $(l-\frac12)^2$ over the $n$ factors is $nX^2+n(n^2-1)/12$. With $1-u\le e^{-u}$,
\begin{equation}\label{prod}
\prod_{l=m+1}^{m'}\frac{a_l^2}{(wS)^2}\le\exp\Bigl(CnS^{-2/3}-\frac{c_0}{S^2}\Bigl(nX^2+\frac{n(n^2-1)}{12}\Bigr)\Bigr).
\end{equation}
Let $r=nS^{-2/3}$ and $x=XS^{-2/3}$. The kernel of $S^{1/3}T$ is $S\,T(m,m')$, because the cells have width $S^{-2/3}$. For fixed $(r,x)$ the expansion $1-u=e^{-u+O(u^2)}$ shows that its square converges to $\exp(-x^2r-r^3/12-2\delta r)$, which is $t^2$. By \eqref{prod} the squares are dominated for $n\ge1$ by $C\exp(Cr-c_1x^2r-c_1r^3)$. This function is integrable over $r>0$, $x\in\R$, since the integral over $x$ gives a factor $r^{-1/2}$; replacing $r$ and $x$ by other points of the same or a neighbouring cell changes only constants. The diagonal $n=0$ contributes $O(S\cdot S^{-4/3})\to0$. So the squared kernels converge pointwise and in $L^1$, and the kernels converge in $L^2$. The map $T\mapsto TT^\dagger$ is continuous from the Hilbert--Schmidt norm to the trace norm. Integrating $t^2$ over $x$ gives $c(\delta)$.
\end{proof}

\begin{theorem}\label{th2}
For $w=1+\delta S^{-2/3}$ we have $S^{1/3}\tr\bigl(\sigma(S_z/S)^2\bigr)\to2/c(\delta)$. The root mean square of $S_z/S$ is therefore asymptotically $\sqrt{2/c(\delta)}\,S^{-1/6}$, which is $0.63398\ldots\,S^{-1/6}$ at $w=1$.
\end{theorem}
\begin{proof}
We have $Z\sigma_{mm}=\sum_{m'}|T(m,m')|^2$. In \eqref{prod},
\[nX^2+\frac{n^3}{12}=n\Bigl(m^2+mn+\frac{n^2}3\Bigr)\ge\frac{nm^2}4 .\]
So $Z\sigma_{mm}\le C/m^2$ for $|m|\ge AS^{2/3}$ with $A$ large. For fixed $y=m/S\in(-1,1)$, $y\ne0$, the squares of the products in \eqref{T} are locally geometric with ratio $1-y^2$, with exponentially small tails by the same bound. Hence $S^2Z\sigma_{mm}\to1/(1-(1-y^2))=1/y^2$, that is $m^2Z\sigma_{mm}\to1$. By dominated convergence
\[\sum_m\frac{m^2}{S^2}\sigma_{mm}=\frac1{ZS}\Bigl(\int_{-1}^1dy+o(1)\Bigr)=\frac2{SZ}(1+o(1)) ,\]
where the part $|m|<AS^{2/3}$ contributes at most $A^2S^{-2/3}$. Multiply by $S^{1/3}$ and use Theorem \ref{th1}.
\end{proof}

\section{A lower bound for the relaxation time}

\begin{lemma}\label{lemid}
Let $F=f(S_z)$, $d(m)=f(m-1)-f(m)$ and $e(m)=d(m+1)=f(m)-f(m+1)$. For every $w$
\[\LL^*F=\frac1{2S}\bigl(J^\dagger eJ+V\bigr),\qquad V(m)=\bigl(S(S+1)-m^2+m\bigr)d(m)-w^2S^2e(m),\]
where $d$, $e$ and $V$ stand for the corresponding functions of $S_z$.
\end{lemma}
\begin{proof}
We have $\LL^*F=\frac1{2S}\bigl(J^\dagger[F,J]+[F,J]^\dagger J\bigr)$ and $[F,J]=S^-d$, so
\[\LL^*F=\frac1{2S}\bigl(2S^+S^-d-iwS(S^-d-dS^+)\bigr).\]
Now $S^-d=eS^-$ and $dS^+=S^+e$, and
\[J^\dagger eJ=S^+eS^-+iwS(S^+e-eS^-)+w^2S^2e,\qquad S^+eS^-=S^+S^-d .\]
Insert these and use $S^+S^-=S(S+1)-m^2+m$.
\end{proof}

\begin{theorem}\label{th3}
Let $w=1+\delta S^{-2/3}$, $h\in C_c^2(\R)$ and $F=h(S_z/S^{2/3})$. If $0\le\rho_0\le M\sigma$, then
\[\Bigl|\frac{d}{dt}\tr(\rho_tF)\Bigr|\le C_h(1+M)S^{-1/3}\qquad\text{for all }t\ge0 .\]
Consequently:
\begin{enumerate}[label=(\alph*)]
\item there are $c,\eta>0$ with $\sup_{\rho_0}\norm{\rho_t-\sigma}_1\ge\eta$ for all $t\le cS^{1/3}$, so the mixing time to accuracy smaller than $\eta$ is at least $cS^{1/3}$;
\item let $\langle X,Y\rangle=\tr(\sigma^{1/2}X^\dagger\sigma^{1/2}Y)$ be the KMS inner product. If $\norm{e^{t\LL^*}X}_{\mathrm{KMS}}\le e^{-gt}\norm X_{\mathrm{KMS}}$ for all $t$ and all $X$ with $\tr\sigma X=0$, then $g\le CS^{-1/3}$.
\end{enumerate}
\end{theorem}
\begin{proof}
Since $e^{t\LL}$ is positive and $\sigma$ is stationary, $\rho_t\le M\sigma$ for all $t$. So
\[|\tr\rho_tJ^\dagger eJ|\le M\tr(J\sigma J^\dagger|e|)=\frac MZ\sum_m|e(m)|\le MCS^{2/3},\]
because $\sum|e|$ is at most the total variation of $h$. Next
\[V=S^2(d-e)+(S+m-m^2)d+(1-w^2)S^2e .\]
On the support $|m|\le CS^{2/3}$, and there $d,e=O(S^{-2/3})$, $d-e=O(S^{-4/3})$ and $1-w^2=O(S^{-2/3})$. So $\norm V\le CS^{2/3}$. Divide by $2S$.

(a) Take $0\le h\le1$ not constant and $\rho_0=\sigma^{1/2}F\sigma^{1/2}/\tr(\sigma F)\le\sigma/\tr(\sigma F)$. Let $\sigma_\infty=tt^\dagger/c(\delta)$. By Theorem \ref{th1}, $\tr(\rho_0F)-\tr(\sigma F)$ tends to
\[\frac{\tr(\sigma_\infty^{1/2}h\sigma_\infty^{1/2}h)-(\tr\sigma_\infty h)^2}{\tr\sigma_\infty h}.\]
This is positive by the strict Cauchy--Schwarz inequality, because $\sigma_\infty$ is faithful ($t^\dagger$ is injective) and $h$ is not constant. The difference changes at speed at most $CS^{-1/3}$.

(b) Let $0\le h\le1$ and $X=F-\tr\sigma F$. Then $-\langle X,\LL^*X\rangle=-\tr(\sigma^{1/2}F\sigma^{1/2}\LL^*F)\le CS^{-1/3}$, by the first part applied to $\sigma^{1/2}F\sigma^{1/2}\le\sigma$; this operator has trace at most 1, which is all that was used. And $\langle X,X\rangle$ tends to a positive number.
\end{proof}

\begin{remark}
The inner product $\tr\sigma X^\dagger Y$ gives nothing on complex observables. Indeed
\[-2\Rea\tr(\sigma X^\dagger\LL^*X)=\frac1S\tr\sigma|[J,X]|^2,\]
which vanishes for $X=S^-$, for every $S$ and $w$. In Section \ref{secgap} we therefore use $\tr\sigma(X^\dagger X+XX^\dagger)$. The decay rate in such a norm is a lower bound for the gap of the eigenvalues, never an upper bound.
\end{remark}

\section{The limit equation at the critical drive}

In this section $w=1$. Let
\[Gf=\tfrac12f''+\tfrac12P^2f' .\]
This is the generator of a Brownian motion with drift $P^2/2$, the normal form of a noisy saddle-node bifurcation. The process reaches $+\infty$ in finite time and is started again at $-\infty$. The density $\pi$ of Theorem \ref{th1} with $\delta=0$ is stationary for it.

\begin{proposition}\label{p4}
Consider numbers $\lambda\ne0$ for which some $\rho\in L^1(\R)$, $\rho\ne0$, solves
\[\tfrac12\rho''-\bigl(\tfrac12P^2\rho\bigr)'=-\lambda\rho\]
with equal probability flux at $+\infty$ and $-\infty$. These are exactly the numbers $\lambda=\frac12\mu_ne^{\pm i\pi/3}$, $n\ge1$, where $0<\mu_1<\mu_2<\dots$ are the eigenvalues of the self-adjoint problem
\begin{equation}\label{sa}
-\psi''+s\psi=\mu\frac\psi s\quad\text{on }(0,\infty),\qquad\psi(0)=0 .
\end{equation}
In particular $\Rea\lambda=\mu_n/4$.
\end{proposition}
\begin{proof}
The flux $\frac12P^2\rho-\frac12\rho'$ has derivative $\lambda\rho\in L^1$, so it has limits at $\pm\infty$. Let $R(k)=\int\rho(P)e^{-ikP}dP$. Then $R$ is continuous and bounded, and
\[R''=\Bigl(-ik+\frac{2i\lambda}k\Bigr)R\qquad(k\ne0).\]
Integrating the equation over $\R$ gives $\lambda R(0)=0$, since the fluxes are equal. For $k>0$ put $k=e^{i\pi/6}s$. Then $\psi_{ss}=(s-\mu/s)\psi$ with $\mu=2\lambda e^{-i\pi/3}$. Solutions extend analytically away from 0. At infinity they behave like $s^{-1/4}\exp(\mp\frac23s^{3/2})$, and the recessive solution is the same one on $\arg s=-\pi/6$ and on $\arg s=0$, while all others grow. So boundedness of $R$ selects the recessive solution, and $R(0)=0$ gives $\psi(0)=0$. Multiplying by $\bar\psi$ and integrating over $s>0$ yields
\[\int_0^\infty|\psi'|^2+s|\psi|^2\,ds=\mu\int_0^\infty\frac{|\psi|^2}s\,ds,\]
so $\mu$ is real and positive. The inverse operator is compact in the space with weight $1/s$, by Hardy's inequality at 0 and the potential $s$ at infinity, so the spectrum is discrete; the eigenvalues are simple because the recessive solution is unique. For $k<0$ the conjugate equation gives $\mu=2\lambda e^{i\pi/3}$ in the same way.

Conversely, let $\psi_n$ be an eigenfunction and put $R(k)=\psi_n(e^{-i\pi/6}k)$ for $k>0$ and $R(k)=0$ for $k<0$. At $0+$ we have $R(k)=R'(0+)k+O(k^2)$, because the solution that vanishes at $0$ is analytic there. The kink at 0 produces a delta function in $R''$, which is removed by the factor $k$ in the equation, so $\rho$ solves the original equation. The kink also gives $\rho=\mathrm{const}\cdot P^{-2}(1+o(1))$ at both ends with the same constant. So $\rho\in L^1$ and the fluxes are equal. The other sign follows by complex conjugation.
\end{proof}

A computation in floating point with 41 Laguerre functions gives $\mu_1=2.140700$ and $\mu_2=5.480942$. So $\mu_1/4=0.535175$, and the slowest pair is $0.53518\pm0.92695\,i$.

Let $\lambda_1=\frac12\mu_1e^{i\pi/3}$ and let $\rho_1$ be the corresponding solution. The function
\[f_1(P)=\int_{-\infty}^P\rho_1(-u)\,du+\mathrm{const}\]
satisfies $Gf_1=-\lambda_1f_1$ for the right choice of the constant: differentiate, and note that $f_1'$ satisfies the equation of $\rho_1(-P)$. As $\int\rho_1=0$, we have $f_1(\infty)=f_1(-\infty)$. Moreover $f_1$ is bounded, $f_1-f_1(\infty)=O(1/|P|)$ and $f_1'=O(P^{-2})$. Finally $\int\pi f_1=0$ because $\lambda_1\ne0$.

\begin{theorem}\label{th5}
Let $w=1$, let $h\ge0$, $h\not\equiv0$, in $C_c^\infty(\R)$ be fixed, and start from
\[\rho^S_0=\frac{\sigma^{1/2}h(S_z/S^{2/3})\sigma^{1/2}}{\tr(\sigma h(S_z/S^{2/3}))} .\]
Then for all $t\ge0$
\[\lim_{S\to\infty}\tr\bigl(\rho^S_{S^{1/3}t}\,f_1(S_z/S^{2/3})\bigr)=a_he^{-\lambda_1t},\]
and $h$ can be chosen with $a_h\ne0$.
\end{theorem}

\begin{corollary}\label{cor}
There is $c>0$ with $\liminf_S\sup_{\rho_0}\norm{\rho_{S^{1/3}t}-\sigma}_1\ge ce^{-\mu_1t/4}$ for all $t\ge0$. If along a sequence $S_k\to\infty$ the bound $\norm{\rho_t-\sigma}_1\le Me^{-\gamma S_k^{-1/3}t}$ holds for all initial states and all $t\ge0$ with $M$ independent of $k$, then $\gamma\le\mu_1/4$. For every fixed small $\eta$ the mixing time to accuracy $\eta$ is at least $\frac4{\mu_1}S^{1/3}\bigl(\log\frac1\eta-C\bigr)(1+o(1))$ as $S\to\infty$.
\end{corollary}
\begin{proof}
Use $\norm{\rho-\sigma}_1\ge|\tr(\rho-\sigma)f_1|/\sup|f_1|$, Theorem \ref{th5}, and $\tr\sigma f_1\to\int\pi f_1=0$.
\end{proof}

Theorem \ref{th5} concerns one observable, special initial states and fixed rescaled times. It does not show that $\lambda_1$ is a limit of eigenvalues of $-S^{1/3}\LL$.

\begin{proof}[Proof of Theorem \ref{th5}]
\emph{Symbols.} Let $P_n$ be the coherent-state projector at the point $n=(x,y,z)$ of the unit sphere, and $\dn=(2S+1)\,dn/4\pi$, so that $\int P_n\dn=1$. Let $Q_\rho(n)=\tr\rho P_n$. With $D_a=\nabla_a+i(n\times\nabla)_a$ we have
\[S_aP_n=\bigl(Sn_a+\tfrac12D_a\bigr)P_n,\qquad P_nS_a=\bigl(Sn_a+\tfrac12\overline{D_a}\bigr)P_n .\]
For spin $\frac12$ this is the Pauli algebra, and for general $S$ it follows from the product rule on $2S$ factors. Let $j=x-iy+iw$ be the symbol of $J/S$. Left and right multiplication and integration by parts give, for $F=\int fP_n\dn$,
\[\LL^*F=\int(Lf)P_n\dn,\qquad Lf=v\cdot\nabla f+\frac1SBf,\]
with $v_x=xz$, $v_y=yz-wz$ and $v_z=wy-x^2-y^2$. Here $B$ is a second-order operator with smooth coefficients that are independent of $S$ up to corrections of relative order $1/S$. It satisfies $B1=0$: the zeroth-order coefficient $b$ is a polynomial of low degree with $\int bP_n\dn=0$, and $f\mapsto\int fP_n\dn$ is injective on polynomials of degree at most $2S$. The same argument excludes a zeroth-order term in $Lf$ of order $S^0$. At $n_0=(0,1,0)$ and $w=1$ we have $j=0$. There the operators $D_x\pm iD_y$ both reduce to $\partial_x+i\partial_z$ and their conjugate counterparts to $\partial_x-i\partial_z$, so the second-order part of $B$ is
\[\tfrac14(\partial_x^2+\partial_z^2)-\tfrac14(\partial_x^2-\partial_z^2)=\tfrac12\partial_z^2 .\]
Near $n_0$ we have $v_z=\frac12(z^2-x^2)+O(|x|^3+|z|^3)$.

\emph{Localisation.} Let $g=\phi(S^{1/3}z)\chi(x,y)$ with $0\le g\le1$, $\phi$ and $\chi$ smooth, $\phi$ of compact support, and let $\Omega$ be the area of $\operatorname{supp}g$ on the sphere. We claim
\begin{equation}\label{loc}
\int|j|^2g\,Q_\sigma\dn\le CS^{-1/3}\Omega+o(S^{-2/3}),
\end{equation}
where $C$ depends on $\phi$ but not on $\chi$; the error term may depend on $\chi$. In the proof only the constant in front of $S^{5/3}\Omega$ has to be independent of $\chi$. To see this, write $D_\pm=D_x\pm iD_y$ and $\overline D_-=\overline{D_x}-i\overline{D_y}$. Then $J^\dagger P_nJ=(S\bar j+\frac12D_+)(Sj+\frac12\overline D_-)P_n$. Pair with $\sigma$ and use $J\sigma J^\dagger=1/Z$:
\[\frac1Z\int g\,\dn=\int Q_\sigma\bigl(S^2|j|^2g+E\bigr)\dn,\]
where
\[|E|\le C\bigl(S+S|j||\nabla g|+|\nabla^2g|+|\nabla g|+1\bigr)\ind_{\operatorname{supp}g}\le C\bigl(S+S^{4/3}|j|\bigr)\ind_{\operatorname{supp}g} .\]
The left side is at most $CS^{5/3}\Omega$. Let $a=S^2\int|j|^2gQ_\sigma\dn$, and let $\tilde a$ be the same quantity with a slightly larger cut-off. By the Cauchy--Schwarz inequality $a\le CS^{5/3}\Omega+CS+CS^{1/3}\sqrt{\tilde a}$. Trivially $\tilde a\le CS^2$, so $a\le CS^{5/3}\Omega+CS^{4/3}$, and the same holds for $\tilde a$. If this is inserted once more, the last term is $O(S^{1/3}S^{5/6})=O(S^{7/6})=o(S^{4/3})$. Divide by $S^2$.

We have $|j|\ge|x|$, and $|j|\ge1$ for $y<0$. So in the strip $|z|\le AS^{-1/3}$ the $Q_\sigma$-mass outside $\{|x|<\eps,\,y>0\}$ is at most $C_{A,\eps}S^{-2/3}$, because the area is $O(S^{-1/3})$, and the integral of $x^2Q_\sigma$ over the part $\{|x|<2\eps,\,y>0\}$ is at most $(C_A\eps+o(1))S^{-2/3}$. We always let $S\to\infty$ before $\eps\to0$.

\emph{Slow equation.} For $h_1\in C_c^\infty(\R)$ let $f=h_1(S^{1/3}z)\chi(x/\eps)\ind_{\{y>0\}}$, where now $\chi$ is a smooth cut-off on the line that equals 1 near 0. If $\rho\le M\sigma$ then $Q_\rho\le MQ_\sigma$, and
\[Lf=S^{-1/3}\,(Gh_1)(S^{1/3}z)\,\chi(x/\eps)+\text{errors}.\]
Integrated against $Q_\rho$, the errors are as follows. The term $x^2S^{1/3}|h_1'|$ gives $C\eps S^{-1/3}$. The cubic terms of $v_z$ are bounded by $C(\eps x^2+S^{-1})S^{1/3}$. The term $v_x\chi'/\eps$ is $O(S^{-1/3}/\eps)$ on a set of mass $C_\eps S^{-2/3}$. Finally $S^{-1}(B-\frac12\partial_z^2)f=O((\eps+S^{-1/3})S^{-1/3})$ up to terms supported on the set of mass $C_\eps S^{-2/3}$. So, with $F=\int fP_n\dn$ and with $\mu$ the law of $P=S^{1/3}z$ under $Q_\rho$, the derivative of $\tr\rho_tF$ is
\[S^{-1/3}\bigl(\mu(Gh_1)+O(\eps)+o(1)\bigr).\]
The averaged symbol $\int\phi(S^{1/3}z)P_n\dn$ differs from $\phi(S_z/S^{2/3})$ by $O(S^{-1/6})$ in operator norm, by the binomial distribution of $S_z$ in a coherent state. So the law of $P$ under $Q_\rho$ is asymptotically that of $S_z/S^{2/3}$, and removing $\chi$ costs $o(1)$.

\emph{Limit.} Let $\mu^S_t$ be the law of $S_z/S^{2/3}$ in $\rho^S_{S^{1/3}t}$ and $\pi^S$ its law in $\sigma$. The functions $t\mapsto\mu_t^S(h_1)$ are equicontinuous, and $\mu_t^S\le M\pi^S$ with $\pi^S\to\pi$, which is tight. Every subsequential limit $\mu_t$ satisfies $\mu_t(1)=1$, $\mu_t\le M\pi$ and, letting $\eps\to0$, in integrated form
\begin{equation}\label{weak}
\frac d{dt}\mu_t(h_1)=\mu_t(Gh_1),\qquad h_1\in C_c^\infty(\R).
\end{equation}

\emph{Eigenfunction.} Let $\tilde f=f_1-f_1(\infty)$, let $\theta\in C_c^\infty(\R)$ equal 1 near 0, and test \eqref{weak} with $\theta(P/R)\tilde f$. The additional terms are bounded by $C\bigl(P^2R^{-1}|\tilde f|+R^{-1}|f_1'|+R^{-2}|\tilde f|\bigr)=O(1)$ on a set $c R\le|P|\le CR$, whose $\mu_t$-mass is $O(1/R)$. So $\frac d{dt}\mu_t(\tilde f)=-\lambda_1\mu_t(f_1)$. As $\mu_t(1)=1$, it follows that $\mu_t(f_1)=e^{-\lambda_1t}\mu_0(f_1)$. The limit does not depend on the subsequence, so the whole sequence converges.

\emph{Amplitude.} The number $\mu_0(f_1)$ is a multiple of $\tr(\sigma_\infty^{1/2}h\sigma_\infty^{1/2}f_1)$. If it vanished for all $h\ge0$ in $C_c^\infty$, then by linearity and bounded approximation it would vanish for $h=\overline{f_1}$. But $\tr(\sigma_\infty^{1/2}\overline{f_1}\sigma_\infty^{1/2}f_1)=\norm{\sigma_\infty^{1/4}f_1\sigma_\infty^{1/4}}_2^2>0$.
\end{proof}

We do not prove that \eqref{weak} determines $\mu_t$ uniquely. We only use that every limit satisfies it, and that the mean of $f_1$ therefore has a unique limit.

\section{A lower bound for the gap}\label{secgap}

We begin with a simple bound that holds for every drive. Let $N(X)=\tr\sigma(X^\dagger X+XX^\dagger)$. For every operator $X$
\begin{equation}\label{carre}
\LL^*(X^\dagger X)-\LL^*(X^\dagger)X-X^\dagger\LL^*(X)=\frac1S|[J,X]|^2 .
\end{equation}

\begin{proposition}\label{p60}
For every $w>0$, every eigenvalue $-\lambda\ne0$ of $\LL$ satisfies
\[\Rea\lambda\ge\kappa:=\frac{\smin(J)^2}{2S\,\smax(J)^2},\]
and $\norm{\rho_t-\sigma}_1\le\sigma_{\min}^{-1/2}e^{-\kappa t}$, where $\sigma_{\min}$ is the smallest eigenvalue of $\sigma$. For $w=1+\delta S^{-2/3}$ with any fixed $\delta$, and $S$ so large that $w>0$, we have $\kappa\ge cS^{-7/3}$.
\end{proposition}
\begin{proof}
Let $X_t=e^{t\LL^*}X$. By \eqref{carre} for $X_t$ and $X_t^\dagger$ and $\tr\sigma\LL^*(\cdot)=0$,
\[-\frac d{dt}N(X_t)=\frac1S\tr\sigma\bigl(|[J,X_t]|^2+|[J,X_t^\dagger]|^2\bigr)\ge\frac{\sigma_{\min}}S\bigl(\norm{[S^-,X_t]}_2^2+\norm{[S^+,X_t]}_2^2\bigr).\]
On the spherical tensor operator with indices $(l,m)$ the last bracket is $2(l(l+1)-m^2)\ge2$ for $l\ge1$. So it is at least $2\norm{X_t^0}_2^2$, where $X_t^0$ is the traceless part of $X_t$. If $\tr\sigma X=0$, then $\tr\sigma X_t=0$ and $\tr\sigma X_t^\dagger X_t=\min_a\tr\sigma|X_t^0+a|^2\le\norm\sigma\norm{X_t^0}_2^2$, and likewise for $X_t^\dagger$. So $N(X_t)\le2\norm\sigma\norm{X_t^0}_2^2$. Since $\sigma_{\min}/\norm\sigma=\smin(J)^2/\smax(J)^2$, we get $N(X_t)\le e^{-2\kappa t}N(X)$. For an eigenvector $X$ of $\LL^*$ this is the first claim. For self-adjoint $X$ with $\norm X\le1$ and centred by its mean, $\norm{X_t}^2\le\sigma_{\min}^{-1}\tr\sigma X_t^2\le\sigma_{\min}^{-1}e^{-2\kappa t}$, and duality gives the second claim. Finally $\smax(J)\le(1+w)S+\frac12$ and $\smin(J)^{-2}\le\tr T^\dagger T=Z=O(S^{-2/3})$ by Theorem \ref{th1}.
\end{proof}

This argument replaces $\sigma$ by its extreme eigenvalues. The following theorem avoids that loss.

\begin{theorem}\label{th6}
Fix $-\frac38<\delta_0\le\delta_1$ and let $w=1+\delta S^{-2/3}$ with $\delta_0\le\delta\le\delta_1$. There is $c>0$, independent of $S$ and $\delta$, such that
\begin{equation}\label{P}
\tr\bigl(\sigma|[J,X]|^2\bigr)\ge c\,\tr(\sigma X^2)\qquad\text{for all }X=X^\dagger\text{ with }\tr\sigma X=0 .
\end{equation}
Hence every eigenvalue $-\lambda\ne0$ of $\LL$ satisfies $\Rea\lambda\ge c/(2S)$, and $\norm{\rho_t-\sigma}_1\le CS^{2/3}e^{-ct/(2S)}$ for all initial states. The mixing time to any fixed accuracy is at most $CS\log S$ for $S\ge2$.
\end{theorem}

The power of $S$ is the best possible for this method: at $w=1$ the best constant in \eqref{P} is at most $3+o(1)$, see the end of this section.

\begin{proof}[Proof that \eqref{P} implies the other statements]
By \eqref{carre}, $\frac d{dt}\tr\sigma X_t^2=-\frac1S\tr\sigma|[J,X_t]|^2\le-\frac cS\tr\sigma X_t^2$ for self-adjoint centred $X$. For $X=A+iB$ with self-adjoint $A,B$ we have $N(X)=2\tr\sigma(A^2+B^2)$; apply this to an eigenvector of $\LL^*$. For self-adjoint centred $X$ coming from an operator of norm at most 1, $\norm{X_t}^2\le\sigma_{\min}^{-1}\tr\sigma X_t^2$ and $\sigma_{\min}^{-1}=Z\smax(J)^2\le CS^{4/3}$. Use duality.
\end{proof}

\begin{proof}[Proof of \eqref{P}]
\emph{Step 0: a flat form.} Let $\langle A,B\rangle=\tr A^\dagger B$ and $Y=XT$. As $T$ commutes with $J$ and $JT=1$,
\[\tr\sigma X^2=\frac{\norm Y_2^2}Z,\qquad\tr\sigma|[J,X]|^2=\frac{\norm{[S^-,Y]}_2^2}Z,\qquad\tr\sigma X=\frac{\langle T,Y\rangle}Z=0 .\]
On the spherical tensor $(l,m)$ the form $\norm{[S^-,\cdot]}_2^2$ is $l(l+1)-m(m-1)$. This is zero for $m=-l$ and at least $2l\ge2$ otherwise. Its kernel is $\Aa=\operatorname{span}\{(S^-)^k:0\le k\le2S\}$, the algebra of polynomials in $J$. Let $v$ (no longer the vector field of the previous section) be the orthogonal projection of $Y$ on $\Aa$ and $d=\norm{Y-v}_2$. Then $\norm{[S^-,Y]}_2^2\ge2d^2$, so \eqref{P} follows from $\norm v_2\le Cd$. Write $v=gT$ with $g=vJ\in\Aa$ and $R=X-g$, so that $\norm{RT}_2=d$. As $T\in\Aa$ and $Y$ is orthogonal to $T$, also $\langle T,v\rangle=0$.

\emph{Step 1: $J^\dagger J$ and $JJ^\dagger$ are comparable,} that is $C^{-1}JJ^\dagger\le J^\dagger J\le CJJ^\dagger$. Since $J^\dagger J-JJ^\dagger=2S_z$, it is enough that the operator norms of $|S_z|^{1/2}T$ and $T|S_z|^{1/2}$ are bounded. Let $L=S^{2/3}$, $n=m'-m\ge0$ and $M=\max(|m|,|m'|)$. The quantity $n(m^2+mn+n^2/3)=n(m'^2-m'n+n^2/3)$ is at least $nm^2/4$, at least $nm'^2/4$ and at least $n^3/12$. So \eqref{prod} gives
\[|T(m,m')|\le\frac CS\exp\Bigl(-\frac{cnM^2}{S^2}-\frac{cn^3}{L^3}\Bigr).\]
For $n\ge1$ we have $M^{1/2}e^{-cnM^2/S^2}\le C(S^2/n)^{1/4}$. So the row and column sums of $|T|$ with weight $|m|^{1/2}$ or $|m'|^{1/2}$ are at most
\[\frac CS\Bigl(S^{1/2}+S^{1/2}\sum_{n\ge1}n^{-1/4}e^{-cn^3/L^3}\Bigr)\le CS^{-1/2}L^{3/4}=C .\]
Schur's test gives the claim. As $T^\dagger T=(JJ^\dagger)^{-1}$, $TT^\dagger=(J^\dagger J)^{-1}$ and $g$ commutes with $T$, it follows that
\begin{equation}\label{gT}
\norm{gT^\dagger}_2^2=\tr gT^\dagger Tg^\dagger\le C\norm{gT}_2^2=C\norm v_2^2,\qquad\norm{g^\dagger T^\dagger}_2=\norm{Tg}_2=\norm v_2 .
\end{equation}

\emph{Step 2: duality.} Since $X$ is self-adjoint, $D:=g^\dagger-g=R-R^\dagger$. Let $W=iD=W^\dagger$ and $K=TWT^\dagger=K^\dagger$. Then $\tr RK=\tr(RT\,WT^\dagger)$ has modulus at most $d\norm{WT^\dagger}_2$, and $\tr R^\dagger K$ is its complex conjugate. With \eqref{gT} we get $|\tr DK|\le2d\norm{WT^\dagger}_2\le Cd\norm v_2$. On the other hand $\tr DK=i\tr(T^\dagger DTD)$. Expanding, with $Tg=gT=v$ and $g^\dagger T^\dagger=v^\dagger$,
\[\tr(T^\dagger DTD)=-2\norm v_2^2+2\Rea b(v),\qquad b(v)=\tr(T^\dagger g^2T)=\langle T,vJv\rangle .\]
So
\begin{equation}\label{dual}
\norm v_2^2-\Rea b(v)\le Cd\norm v_2 ,
\end{equation}
and it remains to show $\Rea b(v)\le(1-\theta)\norm v_2^2$ with $\theta>0$ independent of $S$ and $\delta$, whenever $\langle T,v\rangle=0$.

\emph{Step 3: $b$ is a Hankel form of a Markov chain.} We have $T=\sum_kt_k(S^-)^k$ with $t_k=(-1)^k(iwS)^{-k-1}$. Write $v=\sum_k\varphi_kt_k(S^-)^k$ and $\omega_k=|t_k|^2\norm{(S^-)^k}_2^2$; different powers of $S^-$ are orthogonal. Then $\norm v_2^2=\sum\omega_k|\varphi_k|^2$ and $\langle T,v\rangle=\sum\omega_k\varphi_k$. As $t_jt_k=t_{j+k}/(iwS)=-t_{j+k+1}$,
\[b(v)=\sum_{j,k}(\omega_{j+k}-\omega_{j+k+1})\varphi_j\varphi_k,\qquad\omega_i=0\text{ for }i>2S .\]
From $\norm{(S^-)^k}_2^2=(k!)^2(2S+k+1)!/((2k+1)!\,(2S-k)!)$ we obtain
\[q_k:=\frac{\omega_{k+1}}{\omega_k}=\frac{k+1}{k+3/2}\cdot\frac{N^2-(k+1)^2/4}{w^2S^2},\qquad N=S+\tfrac12 .\]
Let $a=1/(2k+3)$ and $b'=(k+1)^2/(4N^2)$. Then $q_k=(1-a)(1-b')N^2/(w^2S^2)$ and $N^2/(w^2S^2)=1-2\delta/L+O(1/S)$. As $a,b'\le1$, we have $a+b'-ab'\ge(a+b')/2$, so $1-q_k\ge c/L$ if $a+b'\ge C/L$ with $C$ large. Otherwise $ab'=O(L^{-2})$, and
\[a+b'\ge\frac1L\Bigl(\min_{x>0}\Bigl(\frac1{2x}+\frac{x^2}4\Bigr)+o(1)\Bigr)=\frac1L\Bigl(\frac34+o(1)\Bigr),\]
with the minimum at $x=k/L=1$. Hence $1-q_k\ge(\frac34-2\max(0,-\delta)-o(1))/L\ge c/L$ for all $k$ and all $S\ge S_0$. This is the only place where $\delta>-\frac38$ is used. So
\[p(j,k)=\frac{\omega_{j+k}-\omega_{j+k+1}}{\omega_j}\]
is a transition matrix on $\{0,\dots,2S\}$, by a telescoping sum, and it is reversible for the weights $\omega$. With $\varphi=\varphi'+i\varphi''$ we have $\Rea b=b(\varphi')-b(\varphi'')$, and both parts are centred. Because of the minus sign the lower end of the spectrum of $p$ is needed as well. So the claim is that \emph{all eigenvalues of $p$ except the simple eigenvalue $1$ have modulus at most $1-\theta$, uniformly in $S$ and $\delta$.}

\emph{Step 4: the spectral gap of the chain.} We use Harris' theorem in the form of \cite{hairer}. Let $\Gamma_k=\Gamma(k+\frac34)/\Gamma(k+1)$, which is comparable to $(k+1)^{-1/4}$, and
\[V(k)=1+L^{1/4}\Gamma_k+C_1(k/L)^{1/2} .\]
We show $pV\le\gamma V+K_0$ with $\gamma<1$ and $K_0$ uniform. The constants are chosen in the following order: $A$ and $C_2$ from (iii), then $C_1$, then $\eps$, then $K_0$, then $R_0$, then $S_0$. We write $\E_j$ and $\Pb_j$ for one step of the chain from $j$, and $k$ for its new position.

(i) \emph{Let $j\le\eps L$.} First consider the pure case $\omega^0_k=\frac12B(k+1,\frac12)=\frac12\int_0^1x^k(1-x)^{-1/2}dx$, which has the ratios $(k+1)/(k+\frac32)$, and call its transition matrix $p^0$. Since $\sum_kx^k\Gamma(k+\frac34)/k!=\Gamma(\frac34)(1-x)^{-3/4}$,
\[\frac{(p^0\Gamma_\cdot)(j)}{\Gamma_j}=\frac{\Gamma(\frac34)^2}{\sqrt\pi}\cdot\frac{\Gamma(j+1)\Gamma(j+\frac32)}{\Gamma(j+\frac34)\Gamma(j+\frac74)}\le\frac{\Gamma(\frac34)^2}{\sqrt\pi}=0.8472\ldots\]
by the log-convexity of $\Gamma$: the arguments have equal sums, and those in the denominator are wider apart. For $j+k\le2\eps L$ the true weights $p(j,k)$ differ from $p^0(j,k)$ by a factor $1+O(\eps)$. Indeed the additional factors in $\omega$ multiply to $e^{O(\eps)}$, and $1-q_i=\frac1{2i+3}(1+O(\eps))$ because $(i^2/S^2+1/L)(2i+3)=O(\eps)$. For $k>\eps L$ the function $L^{1/4}\Gamma_k$ is at most $K_\eps$. Also $\E_j(k/L)^{1/2}\le K$, because $1-q_i\ge ci^2/S^2$ for $i\ge AL$ gives an exponential tail on the scale $L$. For $\eps$ small this gives $pV(j)\le0.9\,V(j)+K_0$.

(ii) \emph{Let $\eps L\le j\le AL$.} Then $1-q_i\le C/L$ for $i\le(A+1)L$, so $p(j,k)\le C/L$ for $k\le L$, and larger $k$ have the exponential tail of (i). So $pV(j)\le K_0$.

(iii) \emph{Let $j\ge AL$.} Then $ci^2/S^2\le1-q_i\le\min(1,Ci^2/S^2)$ for $i\ge j$. So $\E_jk\le CS^2/j^2$, and $\E_j(k/L)^{1/2}\le CL/j\le C$ since $S^2=L^3$. Let $M_j=L^3/j^2$. If $M_j\ge1$, then $\Pb_j(k\le n)\le C(n+1)/M_j$ for $n\le M_j$ (note that $M_j\le j$ for $A\ge1$), so $\E_j(k+1)^{-1/4}\le CM_j^{-1/4}$. If $M_j<1$, this bound is trivial. Thus $\E_jL^{1/4}\Gamma_k\le C_2(j/L)^{1/2}$. With $C_1=4C_2$ we get $pV(j)\le\frac14V(j)+K_0$.

\emph{Minorisation.} Take $R_0>2K_0/(1-\gamma)$, as Harris' theorem requires. The set $\{V\le R_0\}$ lies in $\{c'L\le j\le C'L\}$. For such $j$ and $L\le k\le2L$ we have $\omega_{j+k}/\omega_j\ge c$ and $1-q_{j+k}\ge c/L$, so $p(j,k)\ge c/L$ there. By \cite{hairer} there are $\alpha<1$ and $\beta>0$, depending only on these uniform constants, such that $p$ contracts by the factor $\alpha$ the seminorm
\[\sup_{x\ne y}\frac{|\varphi(x)-\varphi(y)|}{2+\beta V(x)+\beta V(y)} .\]
An eigenfunction that is not constant has positive seminorm, so its eigenvalue has modulus at most $\alpha$. As $p$ is self-adjoint in $\ell^2(\omega)$, this is the claim, with $\theta=1-\alpha$.

\emph{Conclusion.} By \eqref{dual} and steps 3 and 4, $\theta\norm v_2^2\le Cd\norm v_2$, that is $\norm v_2\le Cd$, and $\norm Y_2^2=d^2+\norm v_2^2\le C\norm{[S^-,Y]}_2^2$. This proves \eqref{P} for $S\ge S_0$. For the finitely many $S<S_0$ the best constant in \eqref{P} is positive: if the left side vanishes, then $d=0$ in step 0, so $X=g$ is a self-adjoint polynomial in $S^-$, hence a constant, hence zero. It is continuous in $\delta\in[\delta_0,\delta_1]$ as long as $w>0$; here $w>0$ holds because $\delta_0>-\frac38$ and $S\ge\frac12$.
\end{proof}

The size $S_0$ in this proof grows without bound as $\delta_0\to-\frac38$. For $\delta\le-\frac38$ some of the numbers $p(j,k)$ are negative, and the argument does not apply.

\begin{proof}[Optimality of the power in \eqref{P}]
Let $w=1$ and $X=S_x=(J+J^\dagger)/2$. Then $\tr\sigma S_x=0$, because $\tr\sigma J=\langle T,1\rangle/Z$ is imaginary. As $[S^-,S_x]=-S_z$, the left side of \eqref{P} is $\tr\sigma S_z^2=\frac{2S}Z(1+o(1))$ by Theorem \ref{th2}. For the right side, $\tr\sigma J^\dagger J=(2S+1)/Z$ and $\tr\sigma JJ^\dagger=(2S+1)/Z-2\tr\sigma S_z=\frac{2S}Z(1+o(1))$. Moreover
\[\tr\sigma J^2=\frac{\langle T,J\rangle}Z=\frac1Z\Bigl(-(2S+1)+\frac23(2S+1)\Bigl(1+\frac1S\Bigr)\Bigr).\]
Together $\tr\sigma S_x^2=\frac{2S}{3Z}(1+o(1))$, and the ratio tends to 3.
\end{proof}

So the variance of $S_x$ decreases at first only at a rate of order $1/S$, although its decay at later times may be much faster. A gap bound better than $1/S$ needs a different norm, for example one that is averaged over time.

\section{Numerical values}

The following values were computed in floating point. They illustrate the results and are not used in the proofs.

Theorems \ref{th1} and \ref{th2} at $w=1$: for $S=100,400,1600$ we find $S^{2/3}Z=5.461,\,5.248,\,5.135$, with limit $4.976$, and $S^{1/6}$ times the root mean square of $S_z/S$ equal to $0.640,\,0.632,\,0.630$, with limit $0.634$.

Theorem \ref{th5}: the slowest non-real pair of eigenvalues found for $-S^{1/3}\LL$ is $0.6258\pm0.8635i$ for $S=50$, $0.5891\pm0.8859i$ for $S=200$ and $0.5817\pm0.8909i$ for $S=300$. Linear extrapolation in $S^{-1/3}$ from the last two gives $0.530\pm0.925i$, to be compared with $0.5352\pm0.9270i$ from Proposition \ref{p4}.

The smallest real part of a non-zero eigenvalue of $-\LL$ belongs to another eigenvalue, which is real in the cases $S=12.5,25,50$. Its values at $w=1$ are:
\begin{center}
\begin{tabular}{lcccccc}
\toprule
$S$ & 12.5 & 25 & 50 & 100 & 200 & 300\\
\midrule
$S^{1/3}\cdot$ gap & 0.3726 & 0.3287 & 0.2937 & 0.2656 & 0.2430 & 0.2317\\
\bottomrule
\end{tabular}
\end{center}
They still decrease at these sizes and do not determine the power of $S$. Since the entries are below $\mu_1/4$, we do not expect the bound of Corollary \ref{cor} to be sharp.

Theorem \ref{th6}: the best constant in \eqref{P} at $w=1$ is $1.041,\,0.947,\,0.900,\,0.890$ for $S=1,5,10,12$. The second and the lowest eigenvalue of $p$ are $0.378$ and $-0.479$ for $S=10$, $0.406$ and $-0.309$ for $S=100$, and $0.515$ and $-0.259$ for $S=1000$. The second eigenvalue still grows slowly.

\section{Open questions}
\begin{enumerate}
\item What is the power of $S$ in the mixing time at $w=1$? It lies between $S^{1/3}$ and $S\log S$.
\item Is there an upper bound of order $S^{-1/3}$ for the gap of the eigenvalues? Theorem \ref{th5} controls fixed rescaled times only, and the generator is not normal.
\item Does equation \eqref{weak} determine the law $\mu_t$ uniquely?
\item Does \eqref{P} hold with a uniform constant for $\delta\le-\frac38$?
\end{enumerate}

\section*{Code}
Programs for the numerical values are at \url{https://github.com/ssenge/LAIF}, folder \path{laif/critically-driven-spin-relaxation}.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}